\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,66,114}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Undecidability of identity and membership for two-by-two rational matrix semigroups},
  pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Rp}{\Z[1/p]}
\newcommand{\Gp}{\SL_2(\Rp)}
\newcommand{\mat}[4]{\begin{pmatrix}#1&#2\\#3&#4\end{pmatrix}}
\newcommand{\col}[2]{\binom{#1}{#2}}
\newcommand{\typ}[1]{\mathsf{#1}}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\tr}{tr}
\title{Undecidability of identity and membership\\
for \(2\times2\) rational matrix semigroups}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For every prime \(p\), the identity and membership problems for finitely
generated subsemigroups of \(\Gp\) are computably enumerable complete.
In each problem the entire input can be placed in the upper left entry
of a matrix \(\bigl(\begin{smallmatrix}t&-1\\1&0\end{smallmatrix}\bigr)\).
For identity this matrix is added to a fixed list of generators.
For membership it is the target of a fixed semigroup, and one can take
\(t\in\Z-p^{-2}\).
We lift the digit instructions of Quartz, Shevchenko, De Sterck and Liu
from a computation on lines to an exact matrix product. A triangular
matrix supplies one digit of a correction to the first column at each
step. Two changes of lattice at \(p\) ensure that products of
minimal denominator encode valid computations. For identity we add a
terminal matrix that turns a successful computation into a quarter-turn.
\end{abstract}

\section{Introduction}

Given a finite set \(S\) of matrices, write \(S^+\) for the products
\(A_k\cdots A_1\) with \(k\ge1\) and \(A_i\in S\). The factors can
occur in any order and may repeat. The \emph{identity problem} asks
whether \(I\in S^+\). The \emph{membership problem} asks whether
\(T\in S^+\) for a given matrix \(T\).

For nonsingular \(2\times2\) integer matrices, Potapov and Semukhin
proved that membership is decidable~\cite{PS}. For \(\SL_2(\Z)\), identity and membership are
NP-complete by work of Bell, Hirvensalo and Potapov~\cite{BHP,BHP24}.
Potapov~\cite[p.~17]{Pot} asked about both problems for
\(\GL_2(\Q)\). We show that inverting any one prime suffices for
undecidability, even with determinant one throughout.

Fix a prime \(p\) and put \(G_p=\Gp\) and
\(C(t)=\bigl(\begin{smallmatrix}t&-1\\1&0\end{smallmatrix}\bigr)\).
Completeness is under computable many-one reductions.

\begin{theorem}[Identity]\label{thm:identity}
For some fixed finite \(F_p\subset G_p\), the set
\[
  \bigl\{a\in\Z : I\in (F_p\cup\{C(a+p^{-15})\})^+\bigr\}
\]
is computably enumerable complete.
\end{theorem}

\begin{theorem}[Membership]\label{thm:membership}
For some fixed finite \(H_p\subset G_p\) with \(I\notin H_p^+\), the set
\[
   \bigl\{a\in\Z : C(a-p^{-2})\in H_p^+\bigr\}
\]
is computably enumerable complete.
\end{theorem}

The two input matrices have fixed denominators \(p^{15}\) and \(p^2\),
respectively. Both generating lists can be taken to have at most
\(p^{30}+45\,000\) entries, including the extra generator in
Theorem~\ref{thm:identity} (Appendix~\ref{app:count}).
Before the changes of basis putting the inputs in companion form,
the same fixed set works for both problems (Corollary~\ref{cor:common}).
In particular, both problems are undecidable in \(\SL_2(\Q)\) and
\(\GL_2(\Q)\).

\subsection{From one column to two}

A computation on a rational line can be tested by a rank-one matrix
whose kernel is the desired line. Quartz, Shevchenko, De Sterck and
Liu~\cite{QSDL} use this observation to prove undecidability of mortality
for \(2\times2\) integer matrices. We use their digit instructions, their fixed machine
and, for membership, their reversed program. We transfer the local
instructions to powers of an arbitrary prime and give a new state
encoding. This prescribes one column. To hit a matrix target we
must specify the product on a \emph{basis}.

Suppose for the moment that a computation has delivered the desired
second column \(Y\) of an integral matrix of determinant one. If \(W\)
is the desired first column, the one we have is \(W+bY\) for some
unknown integer \(b\). Right multiplication by a shear removes the
error. Allowing arbitrary shears as generators, however, would already
give positive products equal to the identity. We build the correction
into the computation instead. Each step on the left is matched by a
triangular matrix on the right. A computation of length \(n\) then
offers \(n\) digits in a large base \(P\). If the error needs more digits, a
loop at the start supplies extra positions while leaving \(b\) unchanged.

This gives words of a particular shape. For example, a start \(A\)
and two steps \(G_1,G_2\) use three corrections \(K_i\), matched from
the inside out as follows.
\[
 \underbrace{G_2\,
   \underbrace{G_1\,
     \underbrace{A\,K_3}_{\text{start}}\,
   K_2}_{\text{first step}}\,
 K_1}_{\text{second step}} .
\]
What forces a word to have this shape? A positive product may contain
many starts, or take a wrong step and then try to start again.
We put the two sides in different bases. Modulo \(p^2\) their image
and kernel lines then specify which neighbours can cancel. Each large
cancellation either verifies one more part of a computation or leaves
a factor that can never take part in a large cancellation again.
This accounts for all words, including at \(p=2\) and \(3\), where
some distinct lines agree modulo \(p\).

For membership we read the result of a computation at the smallest
possible denominator. For identity we add a matrix that can remove
this last denominator at a designated state. We choose it so that
the corrected product is a quarter-turn \(J\), giving the identity
after four repetitions.

The position of the input determines the direction of the simulation.
For membership we run a program backwards and read the input from
the final column. For identity we run it forwards. Repeated use of
a single input matrix initializes the counters and provides enough
steps for any finite run.

\paragraph{Related decidability result.}
Diekert, Potapov and Semukhin~\cite{DPS} proved decidability of
membership for flat rational subsets of \(\GL_2(\Q)\) over
\(\GL_2(\Z)\). Such sets are finite unions of products
\(g_0L_1g_1\cdots L_k g_k\), with \(L_i\) rational subsets of
\(\GL_2(\Z)\) and \(g_i\) fixed rational matrices. The resulting
denominators are bounded. In our fixed semigroup even the powers
of a single start have unbounded denominators
(Corollary~\ref{cor:inverse}).

The two parts of the proof meet in Section~\ref{sec:finish}.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small,inner sep=3pt}]
  \node (correct) at (0,0) {\S\ref{sec:correction} Correction};
  \node (generate) at (3.6,0) {\S\ref{sec:construction} Generators};
  \node (cancel) at (7.2,0) {\S\ref{sec:sound} Cancellation};
  \node (source) at (0,-.85) {\cite{QSDL} Arithmetic};
  \node (encode) at (3.6,-.85) {\S\ref{sec:digits} Encoding};
  \node (program) at (7.2,-.85) {\S\ref{sec:programs} Programs};
  \node[align=center] (finish) at (11,-.425)
    {\S\ref{sec:finish} Reductions\\Theorems \ref{thm:identity}, \ref{thm:membership}};
  \draw[->] (correct) -- (generate);
  \draw[->] (generate) -- (cancel);
  \draw[->] (source) -- (encode);
  \draw[->] (encode) -- (program);
  \draw[->] (cancel.east) -- (finish.west);
  \draw[->] (program.east) -- (finish.west);
\end{tikzpicture}
\end{center}

\section{Correcting the first column}\label{sec:correction}

Write \(E=(1,0)^t\), \(S=(0,1)^t\), and use \([W,Y]\) for the matrix
with columns \(W,Y\). We read matrix products from right to left.
Our parameters are
\begin{equation}\label{eq:parameters}
  w=p^2,\qquad s=w^2=p^4,\qquad P=p^r,
  \qquad r\ge14\ \text{even}.
\end{equation}
The base \(P\) will be chosen after the finite control graph is known.
The choice of an even exponent lets us divide a matrix of determinant
\(P\) by \(\sqrt P\) inside \(\Rp\).

\subsection{Vector updates}

We start with a finite list of primitive integral columns \(Y_0\)
and a finite list of integral matrices \(F\) of determinant \(P\).
Here primitive means that the coordinates are relatively prime.
From a reached column \(Y\) we allow the step
\begin{equation}\label{eq:step}
       Y\longmapsto FY/P \qquad\text{if }FY\in P\Z^2 .
\end{equation}
All starts count as reached. We require the following properties.
\begin{enumerate}
\item Every reached \(Y\) is primitive and satisfies \(Y\equiv E+S\pmod s\).
\item Every \(F\) satisfies
\begin{equation}\label{eq:F}
    F\equiv F_0=\mat{1}{-1}{0}{0}\pmod s,\qquad
    (P/s)\mid F_{2j}\quad(j=1,2).
\end{equation}
\item If the step at \(Y\) is forbidden, then
\begin{equation}\label{eq:gap}
      4\le v_p((FY)_1)\le r-8 .
\end{equation}
\end{enumerate}
The gap in~\eqref{eq:gap} makes the first coordinate of a failed test
visible even after the changes of basis. We take \(v_p(0)=+\infty\).

A \emph{completion} of a primitive column \(Y\equiv E+S\pmod s\)
is a matrix \(U=[W,Y]\in\SL_2(\Z)\) with \(W\equiv E\pmod s\).
Choose \(W\) by B\'ezout and add a multiple of \(Y\) to make
\(W_2\equiv0\pmod s\). The determinant gives \(W_1\equiv1\pmod s\).
Thus every completion satisfies
\begin{equation}\label{eq:U}
        U\equiv U_0=\mat{1}{1}{0}{1}\pmod s.
\end{equation}
For each start choose a completion \(U_{\mathrm{in}}=[W_0,Y_0]\) with
\begin{equation}\label{eq:start}
    (P/s)\mid (W_0)_2,\qquad D_{\mathrm{in}}=[W_0,PY_0].
\end{equation}
Starting from a B\'ezout column \(W\), solve
\(W_2+t(Y_0)_2\equiv0\pmod{P/s}\) and set \(W_0=W+tY_0\).
This works since \((Y_0)_2\) is a unit modulo \(P/s\).
As \(s\mid P/s\), the determinant gives \((W_0)_1\equiv1\pmod s\).
Start the computation with \(D_{\mathrm{in}}\).
We may also specify a finite list of terminal columns \(Y_*\) with
chosen completions \(U_*\). A computation reaching \(Y_*\) can take
one last step with
\begin{equation}\label{eq:N}
      N_*=\mat{1}{0}{0}{P} U_*^{-1}, \qquad N_*Y_*=PS .
\end{equation}
This step sends the final column to \(S\). We will exclude identity words whenever all
terminal columns satisfy the separation condition
\begin{equation}\label{eq:terminalgap}
    4\le v_p(\det[Y,Y_*])\le r-8
    \quad\text{for every reached \(Y\) and every terminal \(Y_*\).}
\end{equation}
The determinant is exactly the first coordinate of \(N_*Y\).
Thus a failed terminal test has the same valuation gap as a
forbidden ordinary step.

\subsection{One correction digit per step}

For \(j\in\Z\) put
\[
                 H_j=\mat{P}{0}{sj}{1} .
\]
If \(U=[W,Y]\) is a completion and \(Y'=FY/P\) is allowed, then
\begin{equation}\label{eq:extension}
      FUH_j/P=[FW+sjY',Y']
\end{equation}
is a completion of \(Y'\). Indeed its determinant is one and
\(FW\equiv E\pmod s\). Similarly \(D_{\mathrm{in}}H_j/P=[W_0+sjY_0,Y_0]\).
Thus every choice of digits preserves the computation. We will use the \(P\) digits
\[
                  \mathcal J=\{-1,0,\ldots,P-2\}.
\]
The number of available positions can be increased by a loop at
the start. The loop we need is
\begin{equation}\label{eq:loop}
     F_{\mathrm{in}}=U_{\mathrm{in}}\mat{1}{0}{0}{P}U_{\mathrm{in}}^{-1}.
\end{equation}
It fixes \(W_0\) and sends \(Y_0\) to \(PY_0\). Section~\ref{sec:finish}
will verify the conditions on vector updates for this extra matrix.

\begin{lemma}[Finite correction alphabet]\label{lem:digits}
Suppose the ordinary steps include~\eqref{eq:loop} for each start.
Take any legal computation starting with \(D_{\mathrm{in}}\).
For an ordinary endpoint \(V\) prescribe any completion \(U=[W,V]\).
Alternatively, take a final step \(N_*\) at its own terminal column
and prescribe \(U=[W,V]=I\). After inserting sufficiently many start
loops immediately after \(D_{\mathrm{in}}\), the product \(D\) of the
resulting \(n\) matrices admits digits \(j_1,\ldots,j_n\in\mathcal J\)
such that
\begin{equation}\label{eq:exact}
                D H_{j_n}\cdots H_{j_1}=P^n U .
\end{equation}
\end{lemma}

\begin{proof}
First use the original computation, of length \(n\) and product \(D\).
We have \(DS=P^n V\) and \(\det D=P^n\). Thus \(\det[DE,V]=1\), so
\(DE=W+bV\) for some \(b\in\Z\). Each matrix sends \(E\) to \(E\)
modulo \(s\), including \(N_*\) by~\eqref{eq:U}. Hence \(s\mid b\).

Inserting \(k\) loops replaces the rightmost factor by
\[
       F_{\mathrm{in}}^k D_{\mathrm{in}}=[W_0,P^{k+1}Y_0].
\]
This multiplies the second column of \(D\) by \(P^k\) and leaves
its first column fixed. Thus we may increase \(n\) at will while
retaining \(DE=W+bV\) and \(DS=P^n V\).

The triangular product fixes \(S\) and sends \(E\) to
\[
             P^n E+s\bigl(j_1+Pj_2+\cdots+P^{n-1}j_n\bigr)S.
\]
We need the sum in parentheses to equal \(-b/s\). With digits
in \(\mathcal J\), these sums fill the integer interval
\[
     [-L_n,P^n-1-L_n],\qquad L_n=1+P+\cdots+P^{n-1}.
\]
Indeed, adding one to each digit gives ordinary base-\(P\) notation.
Since \(P>2\), these intervals exhaust \(\Z\).
\end{proof}

\section{Two changes of lattice}\label{sec:construction}

A correction \(H_j\) fixes \(S\), so placing it on the right preserves
the second column. We need to detect a correction placed on the wrong
side, even if the word contains several starts. To distinguish the two
sides of a matched product, we change basis on each side of its start.
We use
\[
 Q=\mat{w}{2}{0}{1},\qquad
 R=\mat{w}{0}{-1}{1} .
\]
The columns of each matrix span a sublattice of index \(w\) in
\(\Z^2\). Modulo \(w\), \(Q\) has image spanned by \((2,1)^t\),
whereas \(R\) has kernel spanned by \((1,1)^t\). The product \(QUR\)
will retain both lines for every completion \(U\). For the terminal
step put
\begin{equation}\label{eq:L}
 J=\mat{0}{-1}{1}{0},\qquad L=J\adj(R)=\mat{-1}{-w}{1}{0} .
\end{equation}
Replacing \(Q\) by \(L\) at the terminal step has two effects.
The line spanned by \((-1,1)^t\) marks the attempted exit, and
\(LR=wJ\) closes the computation when the exit succeeds.

For a matrix \(M\) whose determinant is an even power of \(p\), write
\(\widehat M=M/\sqrt{\det M}\), using the positive square root.
This normalization is multiplicative. It lets us work with integral
representatives and discard positive powers of \(p\) along the way.

\subsection{The generators and the desired products}

Use the following four families of representatives.
\begin{equation}\label{eq:generators}
\begin{alignedat}{2}
  G_F&=QFQ^{-1},             &\qquad &\text{one per ordinary step},\\
  K_j&=R^{-1}H_jR,           &&j\in\mathcal J,\\
  A&=QD_{\mathrm{in}}R/w^2,              &&\text{one per start},\\
  Z_*&=LN_*\adj(Q),          &&\text{one per terminal}.
\end{alignedat}
\end{equation}
Their determinants are respectively \(P,P,P/w^2,Pw^2\).
Let \(\mathcal S\) consist of their normalizations. All entries are
in \(\Rp\). We will see that the representatives themselves are
integral and have a unit entry at \(p\).

For any completion \(U\) set
\[
                   B(U)=QUR,\qquad \widehat B(U)=QUR/w .
\]
A path without a terminal step, corrected as in~\eqref{eq:exact},
gives
\begin{equation}\label{eq:matched}
  G_{F_{n-1}}\cdots G_{F_1} A K_{j_n}\cdots K_{j_1}
     =\frac{1}{w^2}Q D H_{j_n}\cdots H_{j_1} R
     =\frac{P^n}{w^2} B(U).
\end{equation}
With a terminal step the corresponding product is
\begin{equation}\label{eq:closed}
  Z_* G_{F_{n-2}}\cdots G_{F_1} A K_{j_n}\cdots K_{j_1}
       =\frac1w L D H_{j_n}\cdots H_{j_1} R
       =P^n J .
\end{equation}
Here \(D\) includes \(N_*\) and the prescribed output is \(I\).
After normalization the first word gives
\(\widehat B(U)\) and the second gives \(J\). Since \(J^4=I\),
the second also gives a nonempty identity word.

\subsection{How to recognize a matched product}

For any nonzero rational matrix \(M\) let \(v(M)\) be the minimum
of its entry valuations at \(p\). For invertible \(M\) set
\[
                  d(M)=v_p(\det M)-2v(M).
\]
This quantity is invariant under scalar multiplication. In \(G_p\)
it is twice the exponent of the least common denominator of the
entries. We call an integral matrix \emph{primitive at \(p\)} if
\(v(M)=0\). For such a matrix \(d(M)=v_p(\det M)\).

\begin{proposition}[Small denominators force a computation]\label{prop:small}
Assume~\eqref{eq:terminalgap}, which holds vacuously if there are no
terminals. Every \(T\in\mathcal S^+\) satisfies
\(d(T)\ge4\). If \(d(T)=4\), then \(T=\widehat B(U)\) for a completion
\(U\) of a reached column.
\end{proposition}

In particular, a target \(\widehat B(U)\) with \(U\equiv U_0\pmod s\)
has \(d=4\), since
\begin{equation}\label{eq:Bmod}
  B(U)\equiv \col{2}{1}\begin{pmatrix}-1&1\end{pmatrix}\pmod w,\qquad
  \det B(U)=w^2 .
\end{equation}
Equality of two such targets gives equality of their completions by
cancelling \(Q\) and \(R\). Thus the proposition recovers the exact
second column. It also excludes every identity word under
\eqref{eq:terminalgap}.

\section{Cancellations in arbitrary words}\label{sec:sound}

We prove Proposition~\ref{prop:small}. A product can lose a large
power of \(p\) at a join only if the image of the right matrix lines
up with the kernel of the left matrix. We first make precise how the
smaller losses add up.

\subsection{Short cancellations}

Suppose \(M\) is primitive at \(p\) and \(p^u\mid\det M\). Modulo
\(p^u\) we can write \(M=xy^t\) with a unit entry in each of \(x,y\).
Indeed, pivot on a unit entry and use the vanishing determinant to
recover the opposite entry. The image is the line spanned by \(x\)
and the kernel is the line killed by \(y^t\). Here a line over
\(\Z/p^u\Z\) is generated by a column with a unit entry. Its
generators differ by units.

\begin{lemma}\label{lem:short}
Let \(M_1,\ldots,M_k\) be integral matrices primitive at \(p\) with
\(d(M_i)\ge3\). Write \(M_i=x_i y_i^t\) modulo \(p^2\).
If all \(y_i^t x_{i+1}\) are nonzero modulo \(p^2\), their valuations
\(\kappa_i\) are \(0\) or \(1\) and
\[
      d(M_1\cdots M_k)
          =\sum_{i=1}^k d(M_i)-2\sum_{i=1}^{k-1}\kappa_i .
\]
\end{lemma}
\begin{proof}
For two adjacent factors use outer products modulo \(p^3\).
After division by \(p^{\kappa_i}\) their product is integral and
reduces modulo \(p^2\) to a unit times \(x_i y_{i+1}^t\).
It is primitive at \(p\), retains the right kernel, and has
determinant exponent at least \(3+3-2\ge3\).
Combining factors from the left therefore preserves the next
pairing valuation. The total power extracted is \(\sum_i\kappa_i\).
\end{proof}

\subsection{Which neighbours can match?}

Read lines modulo \(w=p^2\). Denote those of \(E,S\) by the same
letters and write \(\ell_i=\langle(i,1)^t\rangle\).
The five lines \(E,S,\ell_2,\ell_1,\ell_{-1}\) are distinct since
\(w\ge4\). The pairs \(\ell_1,\ell_{-1}\) at \(2\) and
\(\ell_2,\ell_{-1}\) at \(3\) coincide modulo \(p\), so they give
short cancellations as in Lemma~\ref{lem:short}.

Start with any nonempty word in the representatives
\eqref{eq:generators}. We replace adjacent factors by their product
divided by a positive power of \(p\). A factor of type \(\typ B\)
will always be \(B(U)\) for a completion of a reached column.
A step on its left gives a \emph{pending} factor, awaiting a
correction on the right. A failed test gives a factor of type
\(\typ X\). Table~\ref{tab:lines} lists all possibilities.
In rows \(\typ A\) and \(\typ X\) the two possibilities
correspond to the ordinary and terminal cases, respectively.

\begin{table}[ht]
\centering
\caption{Image and kernel modulo \(p^2\) after removal of scalar factors.
The start is an ordinary pending factor.}\label{tab:lines}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}clccc@{}}
\toprule
Type & Representative or meaning & Image & Kernel & \(d\)\\
\midrule
\(\typ G\) & \(G_F\) & \(E\) & \(\ell_2\) & \(r\)\\
\(\typ Z\) & \(Z_*\) & \(\ell_{-1}\) & \(\ell_2\) & \(r+4\)\\
\(\typ K\) & \(K_j\) & \(S\) & \(\ell_1\) & \(r\)\\
\(\typ B\) & \(B(U)\) & \(\ell_2\) & \(\ell_1\) & \(4\)\\
\(\typ A\) & Start or pending step & \(E\) or \(\ell_{-1}\) & \(S\) & \(r-4\) or \(r\)\\
\(\typ X\) & Failed test & \(E\) or \(\ell_{-1}\) & \(\ell_1\) & \(>4\)\\
\bottomrule
\end{tabular}
\end{table}

Reading a kernel on the left against an image on the right, the
only matching joins are
\begin{equation}\label{eq:rules}
           \typ G\typ B,\qquad \typ Z\typ B,\qquad \typ A\typ K .
\end{equation}
In particular no factor has image \(\ell_1\). A failed test has
kernel \(\ell_1\), and its image occurs in no kernel. It is therefore
permanent. We verify the table and the three replacements next.

For \(\typ G\), the matrix \((Q/w)F\) is integral and congruent to
\(F_0\) modulo \(w\) by the bottom row in~\eqref{eq:F}. Multiplication
by \(\adj(Q)\) gives \(G_F\). For \(\typ Z\) use \(N_* E\equiv E\pmod s\).
Thus
\[
  G_F\equiv E\begin{pmatrix}1&-2\end{pmatrix},\qquad
  Z_*\equiv \col{-1}{1}\begin{pmatrix}1&-2\end{pmatrix}\pmod w .
\]
Also \(K_j=\mat{P}{0}{P+wsj-1}{1}\), and \(\typ B\) was computed
in~\eqref{eq:Bmod}. These reductions all have a unit entry.

For instance, at \(p=2\) an ordinary step directly beside a correction gives
\[
 G_F K_0\equiv
 \mat{1}{-2}{0}{0}\mat{0}{0}{-1}{1}
 \equiv\mat{2}{2}{0}{0}\pmod 4 .
\]
Exactly one factor of two cancels, so \(d(G_F K_0)=2r-2\).

\subsection{A step on the left}

Both kinds of step have the same calculation. Use \(D=Q\) for an
ordinary step and \(D=L\) for a terminal step. Write \(DE=b\,u\)
according to the following table.
\[
 \begin{array}{c|cc}
 D& b & u\\ \hline
 Q&w&E\\
 L&1&(-1,1)^t
 \end{array}
\]
For an integral \(M\) of determinant \(P\), with first row
\((x,y)\equiv(1,0)\pmod s\) and bottom row divisible by \(P/s\), put
\begin{equation}\label{eq:pending}
              A_D(M)=\frac{D M R}{bw}.
\end{equation}
The start \(A\) is \(A_Q(D_{\mathrm{in}})\). At the first two joins in
\eqref{eq:rules} we have
\begin{equation}\label{eq:left}
       G_F B(U)=w^2 A_Q(FU),\qquad
       Z_* B(U)=w^2 A_L(N_*U).
\end{equation}
For \(D_{\mathrm{in}}\) the bottom row is
\(((W_0)_2,P(Y_0)_2)\), divisible by \(P/s\) by~\eqref{eq:start}.
For \(FU\) and \(N_*U\) the divisibility follows from~\eqref{eq:F}
and~\eqref{eq:N}. All three first rows reduce to \((1,0)\) by
\eqref{eq:U}. We retain \(M\) with the pending factor.

The contribution of the first row of \(M\) to~\eqref{eq:pending} is
\[
                  u\begin{pmatrix}x-y/w&y/w\end{pmatrix}.
\]
It is integral and reduces to \(u(1,0)\) modulo \(w\), since
\(s=w^2\). The contribution of the bottom row vanishes modulo \(w\),
since \(bw\) divides \(w^2\) and \(P/s\) is divisible by \(w^3\).
Hence \(A_D(M)\) is primitive at \(p\) with kernel \(S\) and
determinant \(P/b^2\), as required for \(\typ A\).

\subsection{A correction on the right}

The third join in~\eqref{eq:rules} gives
\begin{equation}\label{eq:right}
          A_D(M)K_j=\frac{D M H_j R}{bw}.
\end{equation}
For a start or a legal ordinary step, \(D=Q\) and \(U'=MH_j/P\)
is a completion by~\eqref{eq:extension} and its start case.
Replace the product by \(B(U')\), extracting \(P/w^2\).
The new column is respectively the start or the result of one
allowed step. This is the sole way a factor of type \(\typ B\) is
created. In particular the use of a reached column in the next test
is justified by induction on the replacements.

In the remaining cases the ordinary step is forbidden or the step is
terminal. Put \(e=v_p(y)\), where \(y=M_{12}\). For an ordinary step
\(y=(FY)_1\), and for a terminal step \(y=\det[Y,Y_*]\).
Thus \(4\le e\le r-8\) by~\eqref{eq:gap} or~\eqref{eq:terminalgap}.
The first row of \(M H_j R\) is
\[
                 (wPx+(wsj-1)y,\ y).
\]
Divide~\eqref{eq:right} by \(p^e/w\). The contribution of this row
is now congruent modulo \(w\) to
\[
                (y/p^e)\,u\begin{pmatrix}-1&1\end{pmatrix}.
\]
The other row contributes zero modulo \(w\), since
\(v_p(bp^e)\le 2+r-8\) and \(v_p(P/s)=r-4\).
This proves primitivity and the two lines for \(\typ X\).
Its determinant exponent is
\[
             2r-2v_p(b)-2(e-2)\ \ge\ 2r-2e\ >4 .
\]

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:small}]
Each replacement shortens the word by one factor. When none applies,
there are \(k\ge1\) factors left, all primitive at \(p\), each with
determinant exponent at least four. All adjacent pairings are nonzero
modulo \(p^2\) by~\eqref{eq:rules}. Lemma~\ref{lem:short} gives
\[
                 d(T)\ge4k-2(k-1)=4+2(k-1).
\]
Thus equality at four requires a single factor of type \(\typ B\).
All removed scalars were positive, so normalization recovers
\(\widehat B(U)\) with its sign fixed. The argument applies to any
order of replacements and any number of starts.
\end{proof}

\section{Digit instructions at a power of a fixed prime}\label{sec:digits}

We construct the vector updates of Section~\ref{sec:correction}.
Two aspects of the construction matter here. We need control of every
prefix of an arithmetic instruction, since a word can stop halfway
through it. We also need to distinguish states at a prime that may be
much smaller than the number of states.

\subsection{The arithmetic input from Quartz et al.}

Use the unary column
\[
               x_n(X)=\col{X^n}{1-X^{n+1}},\qquad n\in\N=\{0,1,\ldots\}.
\]
At a prime \(X=q\) its coordinate ratio has the \(q\)-adic expansion
\(0^n1\,0^n1\cdots\), read from the least significant digit.
Write
\begin{equation}\label{eq:local}
 M_{\delta,k}=\mat{\delta}{0}{Xk}{1},\qquad
 \mathcal D_e=\mat{1}{-e}{0}{X},\qquad
 T(X)=M_{\delta,k}\mathcal D_e M_{1,h}.
\end{equation}
Here \(\delta\in\{1,-1\}\), \(h,k\in\Z[X]\), and
\(e\in\Delta=\{-1,0,1,2,3,4\}\).
A local edge, labelled by \(T\), checks that the ratio of the two
coordinates is \(e\) modulo the base, then applies \(T(X)/X\) to the
column. The second coordinate stays one modulo the base.
On the coordinate ratio \(z\), the middle matrix acts by
\(z\mapsto(z-e)/X\) and \(M_{\delta,k}\) acts by
\(z\mapsto\delta z/(1+Xkz)\). In particular the first auxiliary
map \(M_{1,h}\) preserves the digit being tested.

We use the local instructions of Quartz, Shevchenko, De Sterck and
Liu~\cite[\S\S5.2--5.3, Proposition~6.1 and Appendices~C--D]{QSDL},
written in terms of the period length \(m=n+1\).
\begin{proposition}[Local instructions, {\cite{QSDL}}]\label{prop:local}
For all primes \(q\ge7\), the following partial maps have fixed finite
instruction graphs with edges~\eqref{eq:local} evaluated at \(X=q\).
\[
\begin{array}{lll}
 \toprule
 \text{Instruction}&\text{Update}&\text{Domain}\\
 \midrule
 \text{Increment}&m\mapsto m+1 & \text{all }m\\
 \text{Test}&m\mapsto m & m\bmod d\in A\\
 \text{Division}&m\mapsto m/\ell & \ell\mid m,\quad \ell=2,3\\
 \text{Contraction}&m\mapsto \ell m/5 & 5\mid m,\quad \ell=2,3\\
 \bottomrule
\end{array}
\]
Here \(d\) and the set of residues \(A\) are fixed in each test.
Starting at \(x_{m-1}(q)\), there is a path passing all digit checks
to the next program boundary if and only if \(m\) is in the domain.
Every such path gives the unary line for the stated output. Every prefix passing its
checks has local residue in \(\Delta\), including prefixes of
unsuccessful guesses. The graphs and edge formulas are effective
and independent of \(q\) and \(m\).
\end{proposition}

Appendix~\ref{app:instructions} translates the edge tables
of~\cite{QSDL} into~\eqref{eq:local}, including the sign changes.
A useful example is a scan of a unary period. Deleting \(n\) zeros
and the marker \(1\) returns the exact column \(x_n\), as seen from
\[
     \col{X^n}{1-X^{n+1}}
       \ \xrightarrow{\,n\text{ zeros}\,}\
     \col{1}{1-X^{n+1}}
       \ \xrightarrow{\,1\,}\ \col{X^n}{1-X^{n+1}} .
\]
A finite control can count the length modulo \(d\) during this scan.

\subsection{Specialization}

\begin{lemma}\label{lem:specialize}
Proposition~\ref{prop:local} holds at every integer base \(P>5\),
with equality of the normalized output columns to the unary columns.
\end{lemma}
\begin{proof}
Work first over \(\Z[X]\), starting from \(x_n(X)\). Suppose the current
column is \((a,c)^t\) with \(c(0)=1\). Accept an edge formally if
\(a(0)=e\). Put
\[
        c'=c+Xha,\qquad u=a-ec'.
\]
Then \(X\mid u\), and the next column is
\begin{equation}\label{eq:polynomial}
                \col{\delta u/X}{c'+ku}.
\end{equation}
It again has polynomial entries and second constant coefficient one.
In particular a formal path passes the digit checks at every base.

For every formal prefix, \(a(0)\) reduces to a member of \(\Delta\)
at every prime \(q\ge7\) by the prefix assertion of
Proposition~\ref{prop:local}. Hence \(a(0)\in\Delta\), since one of
these finitely many integers agrees with it modulo infinitely many
primes. At a first formally rejected edge, \(a(0)-e\) is therefore a
nonzero integer of absolute value at most five. The edge fails at
every \(P>5\). This proves equality of the sets of paths, including
unfinished paths.

At a prime \(q\ge7\), the normalized columns stay primitive. Indeed
\(\adj(T(q))(T(q)Y/q)=\delta Y\), so any common divisor of the new
coordinates divides both old ones. The second coordinate is one
modulo \(q\), fixing the sign on a unary line. Thus for a completed
path with output length \(m'\) the polynomial column equals
\(x_{m'-1}(q)\) at every such prime. The prescribed \(m'\) depends
only on the instruction and the input. Polynomial identity gives
the claimed equality at \(P\).
\end{proof}

\subsection{Encoding the state in the column}\label{sec:charts}

We join instruction graphs at program states, keeping all intermediate
states private to their instruction. The resulting path constraints
will be enforced by the single divisibility test~\eqref{eq:step}. We will also use a few explicit
edges of the form~\eqref{eq:local} for which we check the residues
directly. Duplicate each state with signs \(\epsilon=\pm1\). A lifted
edge of sign \(\delta\) from a copy \(y\) of sign \(\epsilon\) goes
to the copy \(z\) of sign \(\epsilon\delta\).
Assign integer labels \(b_y\) to the copies with pairwise distances
at least nine. Put
\begin{equation}\label{eq:chart}
      \Phi_y=\mat{\epsilon s}{1+s b_y}{0}{1},\qquad F=\Phi_z T(P) \Phi_y^{-1}.
\end{equation}
The sign copies ensure \(\det F=P\), including for local negations.

Choose the even \(r\ge14\) in~\eqref{eq:parameters} so that all
nonzero differences between the numbers
\begin{equation}\label{eq:labels}
                  b_y+\epsilon d,\qquad d\in\Delta ,
\end{equation}
have valuation at most \(r-12\). Distinct copies have disjoint intervals
\([b_y-4,b_y+4]\), so the pair of copy and digit is determined by
the number. This choice uses only the labelled graph.

\begin{lemma}\label{lem:packing}
Take the encoded starts \(\Phi_y x_n(P)\) and the matrices
\eqref{eq:chart}. If all legal local prefixes have residues in \(\Delta\),
then the allowed steps~\eqref{eq:step} are exactly the encoded local
steps, and the three conditions on vector updates in Section~\ref{sec:correction}
hold.
In particular, if a designated terminal copy is never visited, its
encoded unary column satisfies~\eqref{eq:terminalgap}.
\end{lemma}
\begin{proof}
The bottom row of \(T(P)\) is divisible by \(P\), and its top row
is \(\delta(1,-e)\) modulo \(P\). Multiplication in~\eqref{eq:chart}
therefore gives an integral \(F\) with
\begin{equation}\label{eq:Fchart}
         F\equiv\mat{1}{-1-s(b_y+\epsilon e)}{0}{0}\pmod{P/s}.
\end{equation}
Indeed the top row contribution to the upper left entry has multiplier
\((\epsilon\delta)s\cdot\delta/(\epsilon s)=1\), and the bottom row
contribution is divisible by \(P/s\). This proves~\eqref{eq:F}.

A local column \(V\) at copy \(y'\) with sign \(\epsilon'\) and
residue \(d\) has encoded column
\[
        Y=\Phi_{y'}V\equiv \col{1+s(b_{y'}+\epsilon'd)}{1}\pmod P .
\]
For a matching copy and digit, the identity
\(FY/P=\Phi_z(T(P)V/P)\) implements the step. Otherwise the first
coordinate of \(FY\) is congruent modulo \(P/s\) to \(s\) times a
nonzero difference in~\eqref{eq:labels}. Its valuation is between
\(4\) and \(4+(r-12)=r-8\), proving~\eqref{eq:gap} and excluding the
step. Induction gives exactly the encoded paths.

The local columns are primitive by the same adjugate argument as in
Lemma~\ref{lem:specialize}. Encoding preserves primitivity away from
\(p\) by the determinant of \(\Phi_y\), and at \(p\) by the second
coordinate. Finally, the determinant of two columns in distinct
copies is again \(s\) times a nonzero label difference modulo \(P\).
Applying this to an unvisited terminal copy proves the last assertion.
\end{proof}

\section{Two ways to supply the input}\label{sec:programs}

Fix a two-counter machine \(\mathcal U\) whose halting set on
counter inputs \((\rho,0)\) is computably enumerable complete. We use
the machine in~\cite[Proposition~4.1 and Appendix~B]{QSDL}, where
the proof gives a computable reduction from register-machine halting.
An instruction increments one counter, or branches on zero and
decrements on the positive branch. We store the counters in
\[
                           v_2(m),\quad v_3(m).
\]
The primes \(2,3,5\) in the program refer to the \emph{length} \(m\).
They play the same roles for every choice of the matrix prime \(p\).

We build two disjoint finite graphs. The first has a fixed start and
a varying output. The second has a fixed start and a fixed terminal.
One edge carries its input. A full unary scan implements any
unconditional change of state. We encode the graphs together by
Lemma~\ref{lem:packing}.

\subsection{A fixed graph with a varying output}\label{sec:reverse}

We recall the reversal in~\cite[Theorem~4.3]{QSDL}. In a forward
simulation, start with \(m=2^\rho\). Increment of the counter for
\(\ell\in\{2,3\}\) multiplies \(m\) by \(\ell\). The positive branch
of a decrement maps \(m\) to \(5m/\ell\) when \(\ell\mid m\), and
the zero branch tests \(\ell\nmid m\) without changing \(m\).
The extra factor \(5\) leaves both counters unchanged. At the halt
state allow a loop decreasing \(m\) by one for \(m>1\), so that every
halting run can end at \(m=1\).

Reverse each edge, taking the inverse on its range. The loop becomes
increment, the counter increments become divisions, and the positive
branches become contractions \(m\mapsto\ell m/5\). These are precisely
the instructions of Proposition~\ref{prop:local}. Hence from the halt
state at \(x_0(P)\) the reversed graph reaches the initial state at
\(x_{2^\rho-1}(P)\) exactly when \(\mathcal U\) halts on \(\rho\).

We add an optional exit at the initial state of \(\mathcal U\).
Scan a whole unary period and apply \(M_{1,1}\) after deleting the
last marker, on that same edge. The scan returns \(x_n(P)\), and
the extra map sends it to \((P^n,1)^t\). The exit leads to a fresh
sink. Its residue is zero or one. Use both sign copies of the start
and let \(f\) be the positive copy of the sink. Every path lifts to
this copy from one of the two starts. By~\eqref{eq:chart} the output
there is
\begin{equation}\label{eq:V}
          V_n=\col{z_n}{1},\qquad z_n=1+s(b_f+P^n).
\end{equation}
The encoded residue determines \(f\), and then the first
coordinate determines \(n\). Thus
\begin{equation}\label{eq:memberpath}
       V_{2^\rho-1}\text{ is reached}
       \quad\Longleftrightarrow\quad \mathcal U\text{ halts on }\rho .
\end{equation}
The exit lets us use the same first column \(E\) in the completion
of every \(V_n\).

\subsection{A fixed terminal with one varying edge}\label{sec:forward}

For identity, the input has to enter the generators. We run
\(\mathcal U\) forward. A contraction can increment either counter
if we can supply a factor of \(5\) each time. We want \(m\) to be \(2^\rho\) times an integer coprime to six
but divisible by an arbitrarily high power of five. We arrange this
with one input-dependent edge.

\paragraph{Adding a variable length.}
Set \(m_0=7\cdot2^\rho\) and \(d=m_0-2\).
For any \(m=n+1\ge2\), we can add \(d\) to \(m\) by one variable
edge followed by a fixed scan. Indeed,
\[
  M_{1,1-P^d}\,x_n(P)=\col{P^n}{1-P^{n+d+1}} .
\]
Combine this auxiliary map with the first zero deletion. The
single varying edge, from a state \(y\) to a private state \(z\), is
\begin{equation}\label{eq:variable}
        \Lambda_d=\mathcal D_0 M_{1,1-P^d}
           =\mat{1}{0}{P^2(1-P^d)}{P} .
\end{equation}
There are \(n-1\) zero deletions left, implemented by a loop at
\(z\), and the only exit deletes a \(1\). These deletions return
\(x_{n+d}(P)\) exactly. All residues are zero or one. We call the
operation a stride.

\paragraph{Choosing the initial length.}
Start at \(m=2\) and take one stride. After each stride test \(m\bmod 7\). If the result
is nonzero, repeat the stride. Otherwise go to a state \(q\).
At \(q\) either begin the simulation or increment \(m\) twelve times
and return to the stride entry. All calls use the very same edge
\eqref{eq:variable}.

The first stride gives \(m_0\) at \(q\). On each later excursion from
\(q\) the residue after twelve increments and \(i\) strides is
\(12-2i\bmod7\). Its first zero for \(i\ge1\) occurs at \(i=6\).
The net increase is \(12+6d=6m_0\). Thus the available lengths at
the start of the simulation are exactly
\begin{equation}\label{eq:fuel}
                      m=m_0(1+6t),\qquad t\in\N.
\end{equation}
Each has \(v_2(m)=\rho\) and \(v_3(m)=0\). For any \(k\) we can arrange
\(5^k\mid m\) by solving \(6t\equiv-1\pmod{5^k}\).

\paragraph{Running the machine.}
Contracting by \(2/5\) and then dividing by two implements division
by five exactly on multiples of five. For the counter associated
with \(\ell=2,3\), the three branches are as follows.
\[
\begin{array}{lll}
\toprule
 \text{Branch}&\text{Operations in order}&\text{Result}\\
\midrule
 \text{Increment}&\text{contract by }\ell/5&\ell m/5\\
 \text{Positive decrement}&\text{divide by }\ell,\ \text{divide by }5
       &m/(5\ell)\\
 \text{Zero}&\text{test }\ell\nmid m,\ \text{divide by }5&m/5\\
\bottomrule
\end{array}
\]
Each completed instruction follows the correct branch and decreases
\(v_5(m)\) by one. A run of \(k\) steps can therefore be realized by
choosing \(m\) as in~\eqref{eq:fuel} with \(v_5(m)\ge k\).
Conversely, running out of factors of five blocks completion of the
next instruction.

At the halt state a zero deletion followed on the same edge by
\(M_{1,P-1}\) sends \(x_n(P)\) to \(x_{n-1}(P)\) when \(n>0\).
The marker-one exit is available exactly at \(n=0\) and fixes
\(x_0(P)\). Use it to enter a fresh terminal state with no outgoing
edges. This gives the equivalence
\begin{equation}\label{eq:idpath}
      \text{the terminal state is visited}
       \quad\Longleftrightarrow\quad \mathcal U\text{ halts on }\rho .
\end{equation}

Use just the positive copy of the start. The scans, strides, tests
and increments before the simulation all have positive sign, and
the simulation has no edge back to this part of the graph.
Hence only the positive lift of~\eqref{eq:variable} is needed.
Keep both copies of the terminal, with their encoded \(x_0(P)\)
as the two designated terminal columns. Every visit gives the
specified column. If the machine does not halt, both copies are
unvisited, as required by Lemma~\ref{lem:packing}.

\section{One input entry}\label{sec:finish}

\subsection{Fixing the generators}

Take the disjoint union of the two graphs. Give each graph a fresh
start state with a single full unary scan leading to its original
entry. Use the same initial signs as before. Each new start copy has
no incoming edge and hence is visited only with its initial column.
In the second graph choose the labels of the two positive copies incident with the
variable edge so that
\[
                         b_z-b_y=s .
\]
This is compatible with separation by nine, since \(s\ge16\).
We can take \(r=30\) for all primes by the label count in
Appendix~\ref{app:count}. Both the labels and \(P=p^{30}\) are
independent of \(\rho\). The variable coefficient in
\eqref{eq:variable} leaves the congruence~\eqref{eq:Fchart} unchanged.
Fix all start and terminal completions. The only terminals used for
the matrices \(Z_*\) are those of the second graph.

For each of the three starting columns add the ordinary
matrix \(F_{\mathrm{in}}\) of~\eqref{eq:loop}. Its determinant is \(P\).
It reduces to \(F_0\) modulo \(s\) by~\eqref{eq:U}, and its bottom
row is divisible by \(P/s\) since \(F_{\mathrm{in}}=
D_{\mathrm{in}}U_{\mathrm{in}}^{-1}\). At its own start it
implements a loop. For every other reached column \(Y\), expansion
in the basis \([W_0,Y_0]\) gives
\[
  F_{\mathrm{in}}Y=\det[Y,Y_0]W_0+P\det[W_0,Y]Y_0 .
\]
The copies of \(Y,Y_0\) are distinct, so the proof of
Lemma~\ref{lem:packing} gives \(4\le v_p(\det[Y,Y_0])\le r-8\).
As \((W_0)_1\) is a unit at \(p\), the first coordinate above
has exactly this valuation. The new
steps therefore satisfy~\eqref{eq:gap} and simply repeat the start
whenever allowed. By induction they preserve the set of reached
columns. Lemma~\ref{lem:digits} now works for both graphs and all
inputs with the same \(P\) digits, regardless of the size or number
of occurrences of the variable matrix.

Omit the variable edge from~\eqref{eq:generators} to obtain the
fixed set \(\mathcal S_0\) of normalized generators. With
\(\Lambda_d\) from~\eqref{eq:variable}, put
\[
             T_n=\widehat B([E,V_n]),\qquad
             X_d=Q\Phi_z \Lambda_d \Phi_y^{-1}Q^{-1}/\sqrt P.
\]
We claim
\begin{align}
 T_{2^\rho-1}\in\mathcal S_0^+
       &\ \Longleftrightarrow\ \mathcal U\text{ halts on }\rho ,
       \label{eq:target}\\
 I\in\bigl(\mathcal S_0\cup\{X_{7\cdot2^\rho-2}\}\bigr)^+
       &\ \Longleftrightarrow\ \mathcal U\text{ halts on }\rho .
       \label{eq:extra}
\end{align}
Indeed, with the variable edge absent the second graph stops
at the stride entry. The terminal copies are
unvisited, so Proposition~\ref{prop:small} excludes \(I\) and forces
every realization of \(T_n\) to reach exactly \(V_n\). The distinct
labels force this visit to occur in the first graph.
Now~\eqref{eq:memberpath} and~\eqref{eq:matched} prove~\eqref{eq:target}.
With the edge present, a nonhalting input still leaves both terminal
copies unvisited by~\eqref{eq:idpath}. A halting input gives \(J\)
by~\eqref{eq:closed} and hence gives \(I\). This proves~\eqref{eq:extra}.

Since \(T_n\) is affine in \(P^n\) by~\eqref{eq:V} and \(X_d\) is
affine in \(P^d\) by~\eqref{eq:variable}, we obtain a common set of
generators for the two reductions.

\begin{corollary}\label{cor:common}
For each \(p\) there is a finite \(\mathcal S_0\subset G_p\) with
\(I\notin\mathcal S_0^+\) such that deciding \(T\in\mathcal S_0^+\)
and deciding \(I\in(\mathcal S_0\cup\{X\})^+\) are both undecidable,
even with \(T\) and \(X\) each restricted to a fixed affine line.
\end{corollary}

\subsection{Putting the input in the upper left corner}

Suppose every \(M\) in a family in \(G_p\) sends a fixed \(v\) to a
fixed \(u\) with \(\det[u,v]\) a unit in \(\Rp\).
In the basis \(D=[u,-v]\) we have
\begin{equation}\label{eq:companion}
                      D^{-1}MD=C(\tr M).
\end{equation}
Indeed the second column is \(-E\), the determinant forces the lower
left entry to be one, and the trace gives the remaining entry.

\begin{proof}[Proof of Theorem~\ref{thm:identity}]
Write \(q=\sqrt P=p^{15}\). The variable generator is
\[
 X_d=q^{-1}Q \Phi_z\mat{1}{0}{P^2(1-P^d)}{P} \Phi_y^{-1} Q^{-1}.
\]
It sends \(v=Q \Phi_y S\) to \(u=q Q \Phi_z S\). Their determinant is
\(qw s(b_z-b_y)=qw s^2\), a unit in \(\Rp\).
For the trace, cyclically move the fixed factors to bring together
\(\Phi_y^{-1}\Phi_z=\bigl(\begin{smallmatrix}1&b_z-b_y\\0&1\end{smallmatrix}\bigr)\).
This gives
\begin{equation}\label{eq:trace}
          \tr X_d=q^{-1}+q+(b_z-b_y)q^3(1-P^d)\in p^{-15}+\Z .
\end{equation}
Conjugate \(\mathcal S_0\) by the fixed basis in~\eqref{eq:companion}
to obtain \(F_p\). Equations~\eqref{eq:extra} and~\eqref{eq:trace}
give a computable reduction to the stated set of integers.
Enumeration of nonempty words and exact rational multiplication
semidecide membership in this set, proving completeness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:membership}]
For \(z=z_n\), the target is
\[
        T_n=\frac1w Q\mat{1}{z}{0}{1}R
            =\frac1w\mat{w^2-wz-2}{wz+2}{-1}{1} .
\]
It sends \(v=E+S\) to \(u=wE\), and \(\det[u,v]=w\).
Thus~\eqref{eq:companion} applies, now with
\[
                   \tr T_n=w-z_n-1/w\in\Z-p^{-2}.
\]
Use this basis to conjugate \(\mathcal S_0\) to \(H_p\).
Equation~\eqref{eq:target} gives the reduction. Enumeration of
words again proves computable enumerability, and conjugation
preserves the exclusion of \(I\).
\end{proof}

The start of the second graph gives a further consequence.

\begin{corollary}\label{cor:inverse}
One can choose \(K\in F_p\) of infinite order such that, on the
inputs of Theorem~\ref{thm:identity}, deciding whether
\(K^{-1}\in(F_p\cup\{C(a+p^{-15})\})^+\) is computably enumerable
complete.
\end{corollary}
\begin{proof}
Use the conjugate of the normalized start \(A\) of the second
graph. Its reduction before normalization has image \(E\) and
kernel \(S\) by Table~\ref{tab:lines}. Lemma~\ref{lem:short} gives
\(d(A^j)=j(r-4)\) for all \(j\ge1\), proving infinite order.
Every positive witness constructed in~\eqref{eq:closed} uses this
start. Rotate the fourth power of the witness to put the start first.
The remaining word represents its inverse. Conversely, any word
for the inverse gives an identity word upon multiplication by \(K\).
Apply the reduction~\eqref{eq:extra} and enumerate words as before.
\end{proof}

\appendix
\section{Reading the local instruction tables}\label{app:instructions}

We give the correspondence with~\cite[v1, \S5.2 and Appendices~C--D]{QSDL}.
In their notation the edge \([a,b;e;A,B]\) represents
\(C_b B D_e A C_a^{-1}\), with \(C_a,C_b\) the state translations.
Remove the translations, write \(X\) for their prime, and take
\(A=M_{1,h}\), \(B=M_{\delta,k}\). The local edge in~\eqref{eq:local}
is then \(B\mathcal D_e A\). At \(X=P\) our encoded update uses
\[
     \frac1P\,\Phi_{(b,\epsilon\delta)} B\mathcal D_e A
                         \Phi_{(a,\epsilon)}^{-1}.
\]
Thus \(e\) is checked before changing the sign copy.
The auxiliary symbols in the next display are those
of~\cite{QSDL}. Each pair is \((\delta,k)\) for \(M_{\delta,k}\).
\[
\begin{array}{c|cccccccc}
 &\mathrm{id}&S&T&T^{-1}&\mathcal N&T\mathcal N&K=T^2\mathcal N&T^2\\ \hline
 (\delta,k)&(1,0)&(1,1-X)&(1,-1)&(1,1)&(-1,0)&(-1,1)&(-1,2)&(1,-2)
\end{array}
\]
The signs follow from
\(M_{\delta_2,k_2}M_{\delta_1,k_1}=
M_{\delta_2\delta_1,k_1+\delta_1k_2}\).
For instance the last edge of division by two reads \(2\) and
applies \(K\) after deletion, giving \(M_{-1,2}\mathcal D_2\).
It takes the copy \(\epsilon\) to \(-\epsilon\).

\begin{table}[ht]
\centering
\caption{Local instructions from~\cite{QSDL}. The argument in the
second column is the number of zeros \(n=m-1\). Counts precede the
sign lift.}\label{tab:modules}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llcl@{}}
\toprule
Length operation & Instruction on \(n\) & Source & Edges\\
\midrule
\(m+1\) & \(\typ{Inc}\) & C.2 & \(4\)\\
\(m\bmod d\in A\) & \(\typ{Test}_{d,B}\), \(B=A-1\bmod d\)
  & C.3 & \(1+d+|B|+\mathbf1_{0\in B}\)\\
\(m/2\) & \(\typ{Div}_2(2a+1)=a\) & C.4--C.5 & \(10\)\\
\(m/3\) & \(\typ{Div}_3(3a+2)=a\) & C.4, C.6 & \(14\)\\
\(2m/5\) & \(\typ{Con}_2(5a+4)=2a+1\) & D.1--D.3 & \(20+10\)\\
\(3m/5\) & \(\typ{Con}_3(5a+4)=3a+2\) & D.1--D.3 & \(18+14\)\\
\bottomrule
\end{tabular}
\end{table}

The prefix condition of~\cite[\S5.3]{QSDL} is particularly important
for contractions. The comparison guesses a split of the unary period
into lengths \(b\) and \(Q'=m-b\) with \(b=4Q'\) intended. A guess
\(Q'<b<2Q'\) can also pass the comparison. The next scan then meets
a first nonzero digit \(4,3\) or \(-1\) according as \(2b\) is less
than, equal to or greater than \(3Q'\)~\cite[Appendix~D.1]{QSDL}.
Each of these digits blocks the required exit at \(1\).
Reserving all six residues in~\eqref{eq:labels} ensures that the
computation cannot switch states at this point.

\clearpage
\section{An explicit generator bound}\label{app:count}

The machine has \(88+73=161\) increments and \(80+28=108\) conditional
decrements. Its reversed program uses \(5\,798\) edges including
cleanup~\cite[Appendices~B.1 and E.1]{QSDL}. In the forward program,
division by five costs \(30+10=40\) edges by Table~\ref{tab:modules}.
An increment costs at most \(32\) and a conditional decrement at most
\((14+40)+(7+40)=101\), summing both branches. This gives at most
\[
                  5\,798+161\cdot32+108\cdot101=21\,858
\]
edges. Allow four edges per full scan. We need two entry scans, the
reverse graph's exit scan, and a scan from the state \(q\) of
Section~\ref{sec:forward} to the forward simulation. The stride
uses three edges, the two tests modulo seven use at most \(16\) each,
the twelve increments use \(48\), and the forward cleanup uses two.
This adds at most \(4\cdot4+3+32+48+2=101\) edges.

There are fewer than \(22\,000\) edges before lifting. Retain only
states accessible in the directed graphs from the two entry states.
Each other state needs an incoming edge, so the lift has fewer than
\(45\,000\) copies. Assign the two labels \(b_y=0,b_z=s\) required in
Section~\ref{sec:finish}, then use \(s+9i\) for the other copies,
starting at \(i=1\). The absolute differences in~\eqref{eq:labels}
are at most
\[
                p^4+9\cdot45\,000+8 < p^{19} \qquad(p\ge2).
\]
Thus every nonzero difference has valuation at most \(18=30-12\).

After lifting there are fewer than \(44\,000\) edge matrices,
including the variable one. Add three start loops, three starts,
two terminal matrices and \(P\) corrections. This gives at most
\(p^{30}+45\,000\) generators. Conjugating to companion form
preserves the count.

\end{document}